\documentclass[11pt]{article}
\usepackage[margin=.9in]{geometry}\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\PP}{\mathbb P}
\title{Three isolated primes in the ternary Goldbach problem}
\author{Wren Aquila}\date{23 November 2026}
\hypersetup{pdftitle={Three isolated primes in the ternary Goldbach problem},pdfauthor={Wren Aquila}}
\begin{document}\maketitle
\begin{abstract}
Every sufficiently large odd integer \(N\) is the sum of three distinct
primes, each at distance at least \(c\log N\,(\log\log N)^{1/325565}\)
from every other prime. One of the three has an isolation radius of
order \(\log N\,\log_2N\,\log_4N/\log_3N\). This answers the
question of Maier and Rassias with the smaller growing function allowed
in their remark. For all but \(O(X^{1-\beta})\) even integers in \([X,2X]\),
there are at least \(cX^\nu\) binary representations with both primes
isolated at the smaller radius, for absolute \(\beta,\nu>0\).
The proof keeps the centres of a two-interval covering coprime to its
modulus and applies classical Goldbach theorems in arithmetic progressions.
\end{abstract}
Maier and Rassias ask whether every sufficiently large odd integer is
a sum of three isolated primes, allowing a smaller growing function
than in their two-isolated-prime theorem~\cite[remark after Theorem 1.3]{mr}.
We obtain one prime at the full radius and two at a common
superlogarithmic radius. The binary argument also gives a power-sized
family of isolated representations for almost all even totals.
Write $\log_j$ for the $j$th iterated natural logarithm and set
\[
   F(N)=\log N\,\frac{\log_2 N\log_4 N}{\log_3 N},\qquad
   B(N)=\log N\,(\log_2 N)^{1/325565}.
\]
The full radius $F(N)$ is the order obtained by Ford, Green, Konyagin,
Maynard and Tao for large gaps between primes~\cite{fgkmt}. Their
covering bound (1.2) supplies the full-radius class in
Appendix~\ref{appendix}. Maier and Rassias use the same order in
Definition~1.2 of~\cite{mr}.
A prime is isolated to radius $h$ here if every integer at
nonzero distance at most $h$ from it is composite.
\begin{theorem}\label{main}
There are positive constants $c,\beta,\nu$ with the following
unconditional assertions for sufficiently large integers.
\begin{enumerate}
\item\label{rep:three} Every odd $N$ is a sum of three distinct primes, one
isolated to radius $cF(N)$ and the other two to radius $cB(N)$.
\item\label{rep:binary} Outside $O(X^{1-\beta})$ even integers $m\in[X,2X]$, there
are $\gg X^\nu$ ordered representations $m=p+p'$ with both
ordinary primes isolated to radius $cB(m)$.
\item\label{rep:two} Every odd $N$ is a sum of three distinct primes, two isolated
to radius $cF(N)$ and the third to radius $c\log N$.
\end{enumerate}
Every prime in these statements may be taken larger than $N^\nu$
or $m^\nu$ after decreasing $\nu$. The moduli which certify
compositeness of neighbours use prime factors $O((\log N)^2)$.
\end{theorem}
Assertion~\ref{rep:three} answers the three-prime question in the Remark after
Maier--Rassias Theorem~1.3 with $g(n)\asymp(\log_2 n)^{1/325565}$
in their Definition~1.1. In assertion~\ref{rep:two} the two
larger radii have the order in their Definition~1.2.
Three summands at the full radius of their Definition~1.2 remain open.

The smaller radius $B$ comes from Gabdullin and Radomskii~\cite{gr}.
They express each large integer as a sum of two integers at distance
at least $(\log N)(\log_2 N)^{C(1/2)-o(1)}$ from every prime, with
$C(1/2)>1/325565$. Their covered intervals include the two centres.
Radomskii has extended the covering to composite polynomial values and
to integers outside the sums of two squares~\cite{rad1,rad2}.
Appendix~\ref{appendix} keeps both centres coprime to the covering
modulus, allowing them to be primes.

At the scale $c\log p$, an upper-bound sieve for prime pairs and
Gallagher's mean of the singular series~\cite{gallagher} show that the primes with no
other prime within $c\log p$ have lower relative density $1-O(c)$ in
each fixed reduced progression. The implied constant is absolute:
for a fixed progression one averages the conditioned pair singular
series over the shifts; at primes dividing the modulus the allowed
shifts have density $1-1/\ell$, cancelling their factor
$(1-1/\ell)^{-1}$. For small $c$ the density theorems of
Shao~\cite{shao} and Alsetri--Shao~\cite{as} give three such
summands for every sufficiently large odd integer and two for almost
all even integers. Here the radii $F$ and $B$ exceed any fixed
multiple of $\log N$ as $N$ tends to infinity.

\section*{Published progression inputs}
\href{https://doi.org/10.1017/CBO9780511666179.016}{M.-C. Liu
and T. Zhan, \emph{The Goldbach problem with primes in arithmetic
progressions}}~\cite{mclz}, give absolute constants $a,d>0$ for the following
statements. Every sufficiently large odd $N$ is a sum of primes in
any three prescribed reduced classes modulo $W\le N^a$ whose sum
is $N\bmod W$. Y. Wang~\cite[p.~218]{ywang} gives these quantifiers
explicitly. For binary Goldbach
at a fixed $W\le X^a$ and two reduced classes $u,v$, the number
of even $m\le X$, $m\equiv u+v\pmod W$, missing the prescribed
representation is $\ll X^{1-d}/\varphi(W)$. This is
\href{https://www.impan.pl/shop/publication/transaction/download/product/82349}
{Bauer--Wang, (1.2)}, with attribution to M.-C. Liu and T. Zhan.
The earlier analytic theorem is a direct prior result for
simultaneity of the binary classes at a smaller power.
Indeed summing over $W\le (2X)^\omega$ and its reduced pairs
costs at most $\sum_{W\le (2X)^\omega}\varphi(W)\ll X^{2\omega}$.
Thus for $\omega<\min(a,d/5)$ there is one omitted set of
$O(X^{1-d/2})$ even $m\le 2X$ outside which every admissible
pair of classes at every one of those moduli has a prime pair.
For the first argument one can alternatively use the three-prime
progression result of
\href{https://doi.org/10.1007/s101140100125}{Zhang and Wang}~\cite{zw}, as recorded after Theorem~0 in
Kong, Song, Ma and Wang~\cite{kong}. J. Liu and T. Zhan~\cite{jlz}
give the earlier almost-all-moduli result used in Section~3 of
Maier and Rassias.

\paragraph{Keeping the primes large and distinct.}
Let $R\asymp X^{2\nu}$ be an auxiliary prime much larger than
every factor of the covering modulus $W$. Keep $WR\le X^\omega$
(or $N^a$ in the ternary application). Among the $R$ possible
first residues modulo $R$ in a compatible pair of classes,
$\gg R$ give both residues in $[R/10,R)$ and unequal. At
most two short intervals and one residue are disallowed.
For three slots there are $\gg R^2$ compatible triples with all
three residues in that range and distinct, by the same elementary
union bound on ordered pairs. If one prime was chosen in advance,
exclude its residue too. Each solution in the lifted classes has
every newly chosen prime $\ge R/10$; different first residues
give distinct representations. The auxiliary prime serves only
to select the sizes and separate solutions.

\section*{Representations}
For the binary assertion take $x=\lambda\log X$ with $\lambda$
a sufficiently small fixed constant. Apply item 1 of the
punctured-cover theorem (Theorem~\ref{cover})
to $m$, getting a squarefree $W$ of logarithm $O(x)$ and a class
$u$ such that $u,m-u$ are units and both punctured intervals of
radius $\gg B(m)$ are covered. The absolute implied constant in
$\log W$ is independent of $\lambda$. Choose $\lambda$, then
$\nu$, so $WR\le X^\omega$. Apply the binary progression input
on the common good set to the lifted classes. Every neighbouring
value exceeds all its possible covering divisors, hence is
composite. This proves assertion~\ref{rep:binary} with $\beta=d/2$, including the multiplicity.

For assertion~\ref{rep:two} take $x=\lambda\log N$ in item 2 of the same covering
theorem. The residues $u,u,N-2u$ are admissible and have the
claimed radii. Apply the ternary progression theorem with the
auxiliary prime. This proves assertion~\ref{rep:two}, including distinctness.

The statement with two full radii and an unrestricted third prime follows
immediately from assertion~\ref{rep:two}, which also gives logarithmic
isolation of the third prime.
Maier--Rassias Theorem~1.3 assumes the generalized Riemann hypothesis
for Dirichlet $L$-functions. The announced proof of this hypothesis by
Alp\"oge~\cite{alpoge}, if confirmed, would also give the two-isolated-prime
statement directly from their theorem.

For assertion~\ref{rep:three} write $T=N/12$, $I=[3T,4T]$ and use the common
binary good set at $X=N/2$. Then $m=N-p$ lies in
$[2N/3,3N/4]\subset[X,2X]$ for every $p\in I$.
Use the class $u=b$ of Theorem~\ref{cover}, item~2, with the excluded
primes specified below. Only the covered interval about $u$ is used. Fix a sufficiently
small exponent $e$ from
\href{https://ora.ox.ac.uk/objects/uuid%3Aaa4199bb-d60f-4da4-875e-7f84b6099d32/files/mf71be4f5154aa0ae79b008e721c48f24}
{Banks--Freiberg--Maynard, Lemma 4.1 and Theorem 4.2}.
Apply their Theorem~4.2 at both $3T$ and $4T$. Let $\mathcal Z$
consist of the entries different from one among $Z_{(3T)^{2e}}$
and $Z_{(4T)^{2e}}$ from their (4.8). By their (4.7) each is a
prime $\gg_e\log_2 N$, as required by our cover. Choose $\lambda$
so small that $W<T^e$ and $W<N^{d/8}$. Its largest prime divisor
is $O((\log N)^2)$. Subtracting the estimates for the single $q=W$
term of their (4.10) at $4T$ and $3T$, with base modulus $q_0=W$
and the prime indicator, gives
\[
         \#\{p\in I\cap\PP:p\equiv u\ (W)\}
                \gg \frac{N}{\varphi(W)\log N}.
\]
Rounding $T$ to an integer affects the interval endpoints by
$O(1)$. All these primes are isolated to radius $\gg F(N)$.
The even remainders $m=N-p$ are distinct and $m\asymp N$.
Only $O(N^{1-d/2})$ fail the common binary progression statement.
There are therefore many choices of $p$ for which the preceding
binary construction applies with the smaller covered radius
at each of the other two primes. Avoid $p\bmod R$ there to
ensure distinctness. This proves the theorem.

\appendix
\section{A covering with two protected centres}\label{appendix}
Write $P(x)=\prod_{p\le x}p$ and use iterated natural logarithms.
A residue $b\bmod W$ has a covered punctured interval of radius $h$
if $(b,W)=1$ and $(b+j,W)>1$ whenever $0<|j|\le h$.
Every prime larger than $P^+(W)+h$ in that class then has only
composite neighbours in the interval. We use two published covers
whose initial centres need not be units.
\begin{theorem}\label{cover}
Fix $K\ge1$ and $c_Z>0$. For sufficiently large $x$, fix an
integer $N$ with $e^{x/K}\le N\le e^{Kx}$ and let $\mathcal Z$ be a set of at most two
specified primes, each at least $c_Z\log x$. For each of the following
assertions take its data first, including $k$ in item 3. For those
data there exist a squarefree modulus $W$ and a class $b\bmod W$
satisfying that assertion, with $(W,Z)=1$ for each $Z\in\mathcal Z$, $\log W=O_{c_Z}(x)$
and $P^+(W)\le3x^2$. The choices of $W$ and $b$ may depend on
the item, $N$, $\mathcal Z$, and, in item 3, $k$.
\begin{enumerate}
\item If $N$ is even, both $b,N-b$ have covered punctured
intervals of common radius $c_1 x(\log x)^{1/325565}$.
\item Take $s=2$ for odd $N$ or $s=1$ for even $N$. Then $b$
has a covered punctured interval of radius
$c_2 x\log x\log_3 x/\log_2 x$, and $N-sb$ has one of radius $c_3 x$.
\item Given any even $k$ up to $c_4 x\log x\log_3 x/\log_2 x$,
both $b,b+k$ are units and every $b+j$ with $0<j<k$ has
a common factor with $W$. One can also cover the two exterior
intervals of length $c_4 x\log x\log_3 x/\log_2 x$ at the endpoints.
\end{enumerate}
The constant in the logarithmic modulus bound is independent of $K$. The construction and bound
also work in item 1 for $\log N=x^{1+o(1)}$.
\end{theorem}
The two inputs are
\href{https://arxiv.org/pdf/2209.03058\#page=5}
{Gabdullin, (2.2) and the completion after (2.1)}, also in
\href{https://doi.org/10.4213/sm9980e}{Gabdullin--Radomskii},
and \href{https://arxiv.org/pdf/1412.5029\#page=3}
{Ford--Green--Konyagin--Maynard--Tao, (1.2)}. The first constructs, for each prescribed even $N$, a class
$b_0\bmod P(Cx)$ with every integer within distance
$y=\lfloor x(\log x)^{1/325565}\rfloor$ of $b_0$ and $N-b_0$
covered by a prime $\le Cx$. The covering statement is uniform
in the integer $N$. In passing from their union of surviving
offsets to two lists one may simply use twice as many primes
in the final interval $(x/2,3x/2]$, so one can take $C=3/2$. The second input gives one
such covered interval about some $b_0$, with
$y\asymp x\log x\log_3 x/\log_2 x$. Translate the interval to put
its centre at zero in offset coordinates. In each use $y\ll x\log x$.

\paragraph{Excluded primes.}
Delete the primes of $\mathcal Z$ that occur in the initial cover.
In each initial interval a newly exposed offset belongs to a covering
class modulo at least one deleted prime $Z$ and has escaped all
retained primes. Count these offsets for each $Z$ by a union bound,
including offsets originally covered by both deleted primes.
For $Z\le\sqrt y$, apply the elementary linear upper sieve on that
progression to a small power of $y/Z$, omitting all of $\mathcal Z$.
All other small primes exclude one class, with remainder $O(1)$
per squarefree modulus in the progression parameter. Omitting at
most two primes $\ge c_Z\log x$ changes the sieve product by a
bounded factor. This gives $O(y/(Z\log x))=O(x/\log x)$ offsets.
For $Z>\sqrt y$, the progression contains $O(\sqrt y+1)$ offsets.
Summing over the at most two deleted primes and over the initial
intervals costs $O(x/\log x)$, with zero cost for empty $\mathcal Z$.

\paragraph{Choosing the centres.}
Move $b_0$ to $b=b_0+t$ with $|t|\le y/4$. The desired second
unit is $N-b$, $N-sb$, or $b+k$ respectively. In the last case
take $k\le y/8$. Put $z=(\log x)^{10}$. These two affine forms
of $t$ have at most two roots at each prime, with fewer roots
than the prime everywhere, by the parity assumptions. At $2$
the second form in item 2 is odd for all odd $b$. The dimension-two
lower sieve shows that $\gg y/(\log z)^2$ shifts avoid all those
roots below $z$. Indeed the local product is at least a constant
times $(\log z)^{-2}$; the level $y^{1/3}$ has total CRT
rounding $O(y^{1/3+o(1)})$ and its logarithmic ratio to $z$ tends
to infinity. The constants here are absolute.

For each surviving $t$, delete all the remaining primes $l\le Cx$
which divide a protected value. Assign expense $y/l+1$ to each
deleted prime, sufficient up to an absolute constant for both lists
of neighbours. On summing over \emph{all} shifts, the total
expense at primes $l>z$ is
\[
   \ll \sum_{z<l\le Cx}(y/l+1)^2
   \ll y^2/z+y\log\log(3x)+x.                                        \tag{1}
\]
The leading coefficients are units at each such $l$. Dividing
by the number of sifted shifts gives $o(x/\log x)$ for some
admissible $t$. For this choice retain all other congruences
with their original translated residues. In case 1 both covered
intervals still contain the radius $y/2$ about the new centres.
In case 2 this holds for the first, and in case 3 every desired
point lies inside the original interval if $c_4$ is small.

In case 2 we also need the shorter interval about $N-sb$.
Before deleting any primes its possible survivors on this list
are $O(x/\log x)$ by the ordinary upper sieve on an interval
of length $\asymp x$ at a small power of $x$, one excluded
residue at every prime there. Deleting the primes charged in (1)
costs at most the same expense. For each $Z\in\mathcal Z$ use the
preceding one-residue upper on this list as well. Consequently
in all three cases $O(x/\log x)$ desired positions still need
a divisor, after omitting the protected positions themselves.

\paragraph{Restoring the punctured intervals.}
Use a separate fresh prime $r\in(x^2,2x^2)$ for each exposed
position and prescribe $b$ to make its value zero modulo $r$.
Each unwanted value is affine with leading coefficient $\pm1$ or
$-2$ in $b$. Avoid the prime divisors of its two determinants
with the protected forms. In cases 1 and 2 the determinants
are nonzero and of size $\ll N+y$, including $N+O(y)$ and
a nonzero multiple of the offset. In case 3 omit the offsets
of both endpoints; the relevant differences are then nonzero
and $O(y)$. At most $O(1+\log(2N)/\log x)$ primes in the pool
are forbidden for any one position, besides those already used
and the at most two primes in $\mathcal Z$. The prime number theorem provides
$\gg x^2/\log x$ choices. CRT now keeps every protected value
a unit, covers all requested offsets, and uses total logarithmic
modulus $O(x)+(\log(2x^2))O(x/\log x)=O(x)$. This also verifies
the asserted relaxed size condition on $N$.

\paragraph{Additional units.}
The same argument protects any fixed admissible set of translates
in one initial gap. The lower sieve then has the corresponding
fixed dimension, (1) gains only the number of roots, and the
last step omits the finitely many pairwise coincidences. In
particular the method for case 2 also gives a single covered
prime class without reference to $N$. All estimates concern
ordinary integer divisibility.

\end{document}